\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.07in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype,booktabs,xcolor,fancyhdr,tikz,hyperref}
\definecolor{navy}{HTML}{133450}
\definecolor{pine}{HTML}{006A63}
\definecolor{clay}{HTML}{963B20}
\definecolor{graytext}{HTML}{465768}
\hypersetup{pdfauthor={Kunal Tyagi},colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=pine,
pdftitle={How smoothness changes what data must be kept},
pdfsubject={A regularity threshold for uniform data compression}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\E}{\mathbb E}

\newcommand{\ind}{\mathbf 1}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\smallhead}[1]{\par\smallskip\noindent{\color{pine}\textbf{#1}}\enspace}
\newcommand{\R}{\mathbb R}

\newcommand{\nm}[1]{\lVert #1\rVert}

\newcommand{\eps}{\varepsilon}
\newcommand{\cF}{\mathcal F}

\newcommand{\T}{\mathsf T}

\newcommand{\B}{\mathbb B}

\newcommand{\row}{\mathrm{row}}
\newcommand{\en}{\mathrm{ent}}
\newcommand{\ud}{\mathrm{d}}

\newcommand{\ang}[1]{\langle #1\rangle}
\begin{document}
\thispagestyle{empty}
\begin{center}
{\color{navy}\LARGE\bfseries How smoothness changes\\[.17em]what data must be kept\par}
\vspace{.48em}
{\large A regularity threshold for learning after compression\par}
\vspace{.55em}
{\normalsize Kunal Tyagi\par}
{\small\href{mailto:hello.jay.tyagi@gmail.com}{\textnormal{hello.jay.tyagi@gmail.com}}\par}
\vspace{.22em}
{\small 2 January 2027}
\end{center}
\begin{abstract}
A data set must be discarded before a network is chosen. How many bits suffice to preserve empirical values and first derivatives for all later choices? For normalized residual attention with input geometry $\alpha=1/r+1/s-1>1/2$ we find a threshold inside the infinitely differentiable activations. If derivatives grow at most as $C^{n+1}(n!)^\sigma$ with $\sigma<1+\alpha$, the optimal bit exponent is $1/\alpha$ in polynomially growing high dimension. For each $\sigma>1+\alpha$, one fixed increasing, strongly convex activation of that order forces exponent two. It can be as close as desired to a quadratic through any prescribed finite number of derivatives. At equality, for any exponent strictly between $1/\alpha$ and two, a gate can attain $1/\alpha$ at small input scale and have lower limiting exponent at least the prescribed value at scale one. Yet every fixed critical gate has upper limiting exponent strictly below two. We prove this by sampling only the residual of a single stored Taylor approximation. For scalar $\tanh$ gates of increasing slope we locate the crossover at a power of log precision. The upper bounds cover arbitrary finite width and depth at bounded total step size. A multiscale expansion with nested sparse anchors gives the smaller exponent. Multilevel sampling gives the larger one. A Fourier mode in the bias separates exponentially many moment-matched laws even for a single scalar unit. These are worst-case storage results. The construction also illustrates how little an asymptotic exponent can say about accessible precision.
\end{abstract}

\section{The decision before training}

Suppose raw observations expire today. Tomorrow the model designer may make any number of adaptive comparisons of empirical values and gradients. Which distinctions between data sets can be erased today? The answer depends on what the designer is allowed to do. We focus on an unusually small change to that permission. Keep the geometry, the constraints on every layer, the duration budget and the observation model fixed. Change how the derivatives of the activation can grow with their order.

For unit $\ell_1$ data and unit $\ell_1$ input rows the following two possibilities coexist. Throughout, dimensions and sample counts grow polynomially and are at least $\eps^{-2}$.
\begin{itemize}
\item A single deterministic state of order $\eps^{-1}\log d$ bits answers every allowed query for any fixed gate of Gevrey order below two.
\item For some smooth gates a state with even $\eps^{-1.99}$ bits eventually fails for a scalar, one-step local model, just to answer values. All derivatives through order one million, for example, can be prescribed to stay within a tiny tolerance of those of one quadratic.
\end{itemize}
In the second case one can match all moments up to order proportional to $\log(1/\eps)$ across an entire hard family. One can even give the encoder those common moments for free. The distinguishing signal comes from a small harmonic selected by the query. Its amplitude and the number of independently distinguishable data sets determine the exponent.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1pt,y=1pt,font=\small]
\fill[pine!10] (0,0) rectangle (166,131);
\fill[navy!11] (166,0)--(332,0)--(332,100)--(166,50)--cycle;
\fill[clay!9] (166,50)--(332,100)--(332,131)--(166,131)--cycle;
\draw[navy] (0,131)--(0,0)--(332,0);
\draw[dashed] (166,0)--(166,131);
\draw[clay,very thick] (166,50)--(332,100);
\foreach \x/\u in {0/0,166/{1/2},332/1} \node[below] at (\x,0) {$\u$};
\foreach \y/\u in {0/1,50/{1.5},100/2} \node[left] at (0,\y) {$\u$};
\node at (349,0) {$\alpha$};
\node at (-2,142) {$\sigma$};
\node[align=center,text=pine] at (82,67) {$1/\alpha$\\all $C^{2,1}$ gates};
\node[align=center,text=navy] at (248,28) {$1/\alpha$\\all gates of this order};
\node[align=center,text=clay] at (240,108) {Two is attained\\by specific gates};
\node[rotate=16.75,fill=white,text=clay,inner sep=2pt] at (244,73.5) {$\sigma=1+\alpha$};
\end{tikzpicture}
\caption{Storage exponents under the dimension and length conditions below. On the sloping boundary every fixed gate stays strictly below two. Some gates have both limiting exponents strictly above $1/\alpha$ there. The upper region describes existence, since smoother gates belong to it too.}
\end{figure}

\smallhead{Beyond the analytic case.}
The analytic companion \cite{post} uses a fixed Taylor radius. For $\sigma>1$ the residual factorial after Taylor division forces shrinking radii in the general estimate. We control the change of anchor in \eqref{eq:cancel}, pay for naming it in \eqref{eq:cest}, and use the sampling complexity of higher derivatives to treat a large critical constant. A single local unit witnesses the hard regimes. Under our score budget the upper bounds cover the whole interacting family.

\smallhead{What the quantifiers buy.}
An estimate for one preselected network could be encoded by writing down its value. Even a guarantee with fixed success probability for \emph{each} subsequent choice need not cover adaptive reuse. We require one event on which all answers are valid. Conversely, the law recovered from a message may be synthetic. We charge the length of the persistent state and allow unbounded offline computation. Neither finding the best model nor learning a population law is part of this task.

\smallhead{Proof plan.}
The lower bound uses a complex orthogonal transform realized in the response to a real bias. The smaller upper bound must overcome a factorial loss in Taylor approximation and avoid writing a dense feature array. We take differences between two Taylor expansions, change both their order and their center, and account for the cost of naming the center using mixed differences. The larger upper bound uses different precisions for frequently and infrequently sampled corrections. Both proofs pass through a class of one-variable tests where the law and all network parameters are allowed to vary.

\section{Model and results}\label{sec:model}

Let $1\le r,s<\infty$ and $\alpha=1/r-1/s'>0$, with $s'$ the conjugate of $s$. Write $X=\B_r^d$ for the closed unit ball in $\R^d$. There are $t$ observations in $X$, with empirical law $\mu$. Denote the maximum row $\ell_q$ norm of a matrix by $\nm{\cdot}_{\row,q}$ and the sum of absolute entries by $\nm{\cdot}_{\en}$. Fix $0<\kappa\le1$. A real gate $g$ is defined on a neighborhood of $[-7,7]$ and has absolute value at most one on that interval. We use $C^{2,1}$ for a twice continuously differentiable gate with Lipschitz second derivative on this interval.

For a finite probability law $\lambda$ on $X$, take any finite width and any finite number $L\ge0$ of residual steps. Start at $z_0(x)=Ax+b$. In a step, $z=z_i$ and
\begin{align}
 S(x,y)&=z(x)^\T Pz(y),\qquad Z(x)=\int e^{S(x,y)}\,\ud\lambda(y),\nonumber\\
 V(x)&=\int e^{S(x,y)}Dz(y)\,\ud\lambda(y),\qquad H(x)=V(x)/Z(x),\label{eq:head}\\
 z_{i+1}(x)&=z(x)+h_i g\big(Bz(x)+CH(x)+b_i\big).\label{eq:update}
\end{align}
The gate acts coordinatewise and matrices can vary at each step. Use
\[
 \nm A_{\row,s}\le\kappa,\ 
 \nm b_\infty,\nm{b_i}_\infty,\nm B_{\row,1},\nm C_{\row,1},
 \nm D_{\row,1},\nm P_{\en},\nm a_1\le1,\quad h_i\ge0,\ \sum_i h_i\le1 .
\]
The output is $J_\lambda=\int a^\T z_L(x)\,\ud\lambda(x)$. Test its ambient derivative $\dot J_\lambda$ along arbitrary simultaneous parameter directions of norm at most one in every displayed block norm, including $\nm{\dot A}_{\row,s}\le1$ even when $\kappa<1$. Times are fixed in differentiation. The model is permutation invariant.

Let $B_g(\eps;d,t,\kappa)$ denote the minimum worst-case bit length of a message permitting additive error $\eps$ on $J_\mu$ and $\dot J_\mu$ for all these queries. A randomized scheme must succeed simultaneously with probability at least $2/3$ per input. All logarithms are natural unless a base is given. Constants can depend on $r,s,g,\kappa$. Say $g\in G^\sigma$, $\sigma\ge1$, if on $[-7,7]$
\begin{equation}\label{eq:gev}
 \sup |g^{(n)}|\le M R^n(n!)^\sigma,\qquad n\ge0,
\end{equation}
for finite $M,R$. Write $K=\eps^{-1/\alpha}$ and consider $\eps\downarrow0$.

\begin{theorem}[Upper bounds and linear necessity]\label{thm:up}
For every $d,t$ the following statements hold.
\begin{enumerate}
\item If $g\in G^\sigma$ for $1\le\sigma<1+\alpha$, then $B_g=O(K\log(2dt/\eps))$. The same holds for $g\in G^{1+\alpha}$ whenever $\kappa$ is sufficiently small and positive. A deterministic state supports arbitrary binary merges.
\item For any $C^{2,1}$ gate, $B_g=O(\eps^{-2}\log(2d/\eps))$ if $\alpha>1/2$. For $0<\alpha\le1/2$ we have $B_g=O(K\log^{C_0}(2d/\eps))$ for a constant $C_0$ depending on $r,s$. These static bounds charge only the message. A public codebook for fixed $d,t,\eps$ can be nonconstructive.
\item If $d\ge K^2$, already $L=0$ requires $\Omega(K\log d)$ bits for all gates.
\end{enumerate}
The upper bounds can return a single empirical law of size $t$ valid for all subsequent choices.
\end{theorem}

\begin{theorem}[A fixed smooth obstruction]\label{thm:low}
Fix any $0<\alpha\le1$ as above, a nonnegative integer $a_0$ and $\delta>0$. For every $\sigma>1+\alpha$ there is one gate in $G^\sigma$, belonging to no smaller Gevrey class, increasing and strongly convex on $[-7,7]$, within $\delta$ in $C^{a_0}$ of $v/16+v^2/256$, with
\[
 B_g\ge \eps^{-2+o(1)}
 \qquad(d\ge 2\log_2(1/\eps),\quad t\ge\eps^{-2})
\]
for every fixed $\kappa>0$ in the model. For $\sigma=1+\alpha$ and any prescribed $0<\beta<2$, there is such a gate with $B_g=\Omega(\eps^{-\beta})$ at $\kappa=1$. Both bounds need only values, width one, one step and $C=0$. The hard inputs agree in all monomial averages through degree $\Omega(\log(1/\eps))$.
\end{theorem}

\begin{corollary}[High-dimensional exponents]\label{cor:exp}
Suppose $d\ge K^2$ and $t\ge\eps^{-2}$ grow at most polynomially in $1/\eps$. For $\alpha>1/2$, $\log B_g/\log(1/\eps)$ tends to $1/\alpha$ below the threshold and to $2$ for the exhibited supercritical gates. At the threshold, for any $1/\alpha<\beta<2$, the \emph{same} gate can give limit $1/\alpha$ at one positive radius and lower limit at least $\beta$ at radius one. For $\alpha\le1/2$ the exponent is $1/\alpha$ for all $C^{2,1}$ gates.
\end{corollary}
At equality and $\alpha>1/2$, Theorem~\ref{thm:hybrid} below further bounds the upper limit strictly below two for every fixed gate in this class. The corollary follows by comparing the bounds. Class membership is nested. A one-sided regularity estimate above the threshold does not force any individual gate to be hard. The critical statement does not identify the exact exponent at radius one.

\section{A single gate that sees high moments}\label{sec:lower}

We give the lower bounds first. Two data sets at output distance greater than $2\eps$ cannot share a successful message once all randomness is fixed. For a finite packing, fix random tapes that give success on at least two thirds of its members, by averaging. This gives a bit lower bound of the base-two logarithm of the packing size up to an additive constant, also for variable-length messages with a worst-case cap.

\smallhead{The linear baseline.}
Take $k=\lfloor cK\rfloor$ with $c>0$ small. A greedy packing of $k$-subsets of $[d]$ gives $\exp(\Omega(k\log d))$ supports with pairwise symmetric difference at least $k/2$ when $d\ge K^2$. Indeed each deletion removes at most $2^k(k+1)d^{k/4}$ supports out of at least $(d/k)^k$. Repeat the point $k^{-1/r}\ind_S$ on support $S$ exactly $t$ times. Duality gives width-one linear output distance at least $\kappa 2^{-1/s'}k^{-\alpha}>2\eps$ for small $c$. This proves the third part of Theorem~\ref{thm:up}.

\subsection{A packing inside a fiber of the moment map}

Take a large integer $p\le d$, $N=2^p$, and identify $v\in\{-1,1\}^p$ with $x(v)=p^{-1/r}v$ padded with zeros. Assume $t\ge N$. Write $\chi_I(v)=\prod_{i\in I}v_i$ for $I\subseteq[p]$.

\begin{lemma}\label{lem:fiber}
There are $\exp(\Omega(N))$ empirical laws of length $t$ on these points and zero whose moments through degree $\lfloor p/4\rfloor$ all agree. For any two of them, the vector $\Delta$ of differences of masses on the $N$ cube points has $\nm\Delta_2\ge c_1N^{-1/2}$ with a universal $c_1>0$.
\end{lemma}
\begin{proof}
There are at least $2^N/(N+1)$ subsets of size $N/2$. Classify these by the sums of each $\chi_I$ for $|I|\le p/4$. The log number of signatures is at most
\[
 \log(2N+1)\sum_{j\le p/4}\binom pj
 \le \log(2N+1)\,2^{p H_2(1/4)}=o(N),
\]
where $H_2$ is binary entropy. Use a largest class and greedily remove Hamming balls of radius $\lfloor N/8\rfloor$ in the $N$ inclusion bits. Each has size at most $2^{NH_2(1/8)}$, leaving exponentially many centers. Give each included point $\lfloor2t/N\rfloor$ copies and use zeros for the remainder. Every monomial restricted to the cube is a constant multiple of a character of no greater degree. Zero multiplicities agree. On at least $N/8$ points the mass difference is at least $1/N$, as claimed.
\end{proof}

\subsection{The spectral witness}

Fix $\omega>0$ and define
\begin{equation}\label{eq:gate}
 g(v)=v/16+v^2/256+
       \xi\sum_{j=1}^{\infty} e^{-\omega j^{2/\sigma}}\cos(\pi j^2v).
\end{equation}
Choose $\xi>0$ once, after $\omega,\sigma,a_0,\delta$. The absolute sum of derivatives of any fixed order converges uniformly. The baseline has absolute value at most $7/16+49/256$, minimum derivative $1/128$ and second derivative $1/128$. Taking the perturbation small in $C^{\max(2,a_0)}$ gives every shape and proximity assertion.

For the derivative of order $m\ge1$ factor off $e^{-\omega j^{2/\sigma}/2}$. The remaining supremum over $u=j^2$ is at most
\[
 \sup_{u\ge0}(\pi u)^m e^{-\omega u^{1/\sigma}/2}
 =\pi^m(2\sigma m/(e\omega))^{\sigma m}.
\]
This proves \eqref{eq:gev}. For even $m>2$ at zero the summands have the same sign. Choosing $j$ nearest $(\sigma m/\omega)^{\sigma/2}$ gives $\log |g^{(m)}(0)|\ge \sigma m\log m-O(m)$. This proves exact order.

Use
\[
 j=\left\lceil\sqrt{p^{1+\alpha}/(4\kappa)}\,\right\rceil,\qquad
 n=j^2,\qquad u(y)=p^{1/r} y/(4n),\quad y\in\{-1,1\}^p .
\]
Then $\nm{u(y)}_s=p^{1+\alpha}/(4n)\le\kappa$. Choose the scalar model $z=u(y)^\T x$, output $z+g(z+b_0)$, $|b_0|\le1$. The pairwise difference $F_y(b_0)$ cancels the linear and quadratic terms for every $b_0$ by Lemma~\ref{lem:fiber}. Extract the positive frequency $n$ over one period.
\begin{equation}\label{eq:fourier}
 \frac12\int_{-1}^1 F_y(b_0)e^{-i\pi n b_0}\,\ud b_0
 =\frac{\xi}{2}e^{-\omega j^{2/\sigma}}
      \sum_v\Delta_v e^{i\pi\ang{y,v}/4}.
\end{equation}
The matrix in this sum is the $p$-fold tensor power of
\[
 \begin{pmatrix}e^{i\pi/4}&e^{-i\pi/4}\\e^{-i\pi/4}&e^{i\pi/4}\end{pmatrix}.
\]
Its Gram matrix is $N I$. Some row therefore has absolute response at least $\nm\Delta_2$. Since the absolute Fourier coefficient is bounded by the supremum of the real function, a single real query witnesses a gap at least
\begin{equation}\label{eq:gap}
       c_2 \xi\, 2^{-p/2}\exp(-\omega j^{2/\sigma}).
\end{equation}
No decoder is asked to estimate an integral over queries.

\begin{proof}[Proof of Theorem~\ref{thm:low}]
Write $w=\log_2(1/\eps)$ and $\gamma=(1+\alpha)/\sigma$. Above the threshold take $p=\lfloor 2w-C w^\gamma\rfloor$. Here $j^{2/\sigma}=O(w^\gamma)$, and choosing $C$ sufficiently large makes \eqref{eq:gap} greater than $2\eps$ eventually. The message needs $\Omega(2^p)$ bits. At equality $j^{2/\sigma}=p(4\kappa)^{-1/\sigma}+o(p)$. For $\kappa=1$ choose $\omega>0$ small enough that
\[
 \beta\left((\log 2)/2+\omega\,4^{-1/\sigma}\right)<\log 2 .
\]
Take $p=\lfloor\beta w\rfloor$. Again the gap exceeds $2\eps$ eventually and $\Omega(2^p)=\Omega(\eps^{-\beta})$. The stated dimension and length ensure $p\le d$ and $N\le t$ in both cases. The choice of $\xi$ changes the onset of the separation.
\end{proof}

\smallhead{Interpretation.}
The phase cost $p^{1+\alpha}$ comes from the normalization of both sides of a dot product. At the frequency needed to make the transform orthogonal, the smooth factor pays $\exp(-\Theta(p^{(1+\alpha)/\sigma}))$. The packing pays another factor $2^{-p/2}$ in signal. Which term dominates changes at $\sigma=1+\alpha$. The reverse direction requires an upper bound on \emph{all} permissible tests.

\subsection{What the scale constant measures}
For \eqref{eq:gate} write $R_g=\limsup_m(\|g^{(m)}\|_\infty/(m!)^\sigma)^{1/m}$. This intrinsic gate type differs from the upper estimate $R_*$ for entire fields below. In fact
\[
 R_g=\pi(\sigma/\omega)^\sigma .
\]
For the upper bound retain $e^{-\omega'j^{2/\sigma}}$ in the supremum for any $\omega'<\omega$ and sum the remaining factor, then send $\omega'$ up to $\omega$. For the reverse bound take the nearest integer in the even-derivative argument. Its relative error tends to zero, changing the logarithm of the summand by $o(m)$. Stirling's formula gives the claimed equality. At $\sigma=1+\alpha$, every $\beta$ strictly below
\[
 \frac{\log 2}{(\log 2)/2+\omega(4\kappa)^{-1/\sigma}}
 =\frac{2}{1+(2\sigma/\log 2)(\pi/(4\kappa R_g))^{1/\sigma}}
\]
is a lower exponent for this example. Neither the amplitude $\xi>0$ nor the starting index of a fixed tail changes this limiting bound. Both can matter substantially at finite resolution.

\subsection{A local spectral test and a temperature crossover}\label{sec:temperature}
The extraction also works without periodicity. Let a gate agree on $[-2,2]$ with an antiderivative of a continuous real integrable function $h$, up to a polynomial of fixed degree. Assume that for each $|b|\ge1$, $h(b+z)$ has a holomorphic extension in $|z|\le c$ bounded there by $D(b)$ with $\int_{|b|\ge1} D(b)\,\ud b\le D_0$. Put $\widehat h(\nu)=\int_\R h(b)e^{-i\nu b}\,\ud b$. Only the continuation of the derivative needs this tail property.

\begin{proposition}\label{prop:tail}
Let $p$ be large, $m=\lfloor p/4\rfloor$, $d\ge p$, $t\ge2^p$ and $\nu\ge \pi p^{1+\alpha}/(4\kappa)$. Some admissible scalar value query separates each pair of Lemma~\ref{lem:fiber} by at least
\[
 \frac{c_1 2^{-p/2}|\widehat h(\nu)|-4D_0(\kappa p^{-\alpha}/c)^{m+1}}{2+2\nu}.
\]
\end{proposition}
\begin{proof}
Use $u=\pi p^{1/r}y/(4\nu)$. Its norm is at most $\kappa$ and the shifts $z_v=u^\T x(v)$ have modulus at most $\kappa p^{-\alpha}$. Let $F(b)$ be the difference of the two antiderivative averages. It coincides with the value gap on $[-1,1]$ since all polynomial terms cancel. The whole-line Fourier transform of $F'$ is $\widehat h(\nu)$ times the same orthogonal sum as in \eqref{eq:fourier}. Choose the corresponding row. Outside $[-1,1]$ the Taylor terms of $h(b+z_v)$ through order $m$ cancel, leaving an integral of absolute value bounded by the numerator's second term by Cauchy's estimate and $\|\Delta\|_1\le2$. Inside, integration by parts bounds the transform by $(2+2\nu)\sup|F|$. This proves the assertion.
\end{proof}

Thus a sequence with $|\widehat h(\nu)|\ge\exp(-C\nu^{1/\sigma})$, $\sigma>1+\alpha$, gives a value lower bound $\eps^{-2+o(1)}$ along corresponding accuracies. Choose $p=\lfloor(4\kappa\nu/\pi)^{1/(1+\alpha)}\rfloor$ and one quarter of the displayed positive gap as $\eps$. The discarded tail is at most $\exp[-\Omega(p\log p)]$. An arbitrary cutoff of the gate would not justify the extraction. A window can create frequencies even for a constant, and shifting the gate also shifts the window.

\smallhead{A standard gate.}
For $g_b(v)=\tanh(bv)$, $b\ge1$, the derivative $h=b/\cosh^2(bv)$ satisfies the tail condition uniformly with $c=1/2$, since on the two tails its complex modulus is at most $C b e^{-2b(|v|-1/2)}$. With $x=\pi\nu/(2b)$,
\[
 \widehat h(\nu)=2x/\sinh x\ge 2e^{-x}.
\]
Indeed the substitution $t=e^{2bv}$ gives the beta integral $2\Gamma(1-i\nu/(2b))\Gamma(1+i\nu/(2b))$ and the reflection formula gives the identity. Set $w=\log_2(1/\eps)$ and $\nu=\pi p^{1+\alpha}/(4\kappa)$. If $b\ge B w^\alpha$ for a constant $B>0$, any $0<\beta<2$ with
\[
 \tfrac12\beta\log 2+\pi^2\beta^{1+\alpha}/(8\kappa B)<\log 2
\]
gives $\Omega(\eps^{-\beta})$ bits at $p=\lfloor\beta w\rfloor$ under the size assumptions of Theorem~\ref{thm:low}. In particular $b/w^\alpha\to\infty$ forces lower limiting exponent at least two. The logistic gate follows by affine rescaling with half the slope parameter.

Conversely consider just the scalar queries $z+h_0g_b(z+b_0)$ here with $0\le h_0\le 1$, including their first derivatives. For $b=o(w^\alpha)$ their exponent is $1/\alpha$ under the growth conditions of Corollary~\ref{cor:exp}. Indeed the derivative bounds for these tests are $D_j\le C b(C b)^j j!$, by the strip $|\operatorname{Im} v|\le\pi/(4b)$, the product rule for a tangent and the unit row bounds. For fixed small $b_*$ in \eqref{eq:small}, $M_b\le \exp(C' b^{1/\alpha})$ suffices by maximizing $(Cb/b_*)^j/(j!)^\alpha$. The deterministic proof below with its tolerance divided by this prefactor costs $K\exp(O(b^{1/\alpha}))\log^C(2dt/\eps)$ bits. The linear lower bound follows by setting the step to zero. For $b=w^{O(1)}$ the scalar sampling bound for $\alpha>1/2$ is $\eps^{-2}$ up to logarithms, because the fixed number of contractions in one layer costs only a polynomial in $b$. Thus in this scalar family the two limiting regimes meet at the logarithmic power $w^\alpha$. The upper calculation does not interchange unbounded slope and unbounded depth.

\subsection{Width and score normalization}
The uniform results extend to the real norm $\|P\|_{\infty\to1}\le1$ and the same bound on $\dot P$. Indeed both $Pv$ and $P^\T v$ then have $\ell_1$ norm at most $\|v\|_\infty$. In every single-variable test and every outer field recursion one side of a score is fixed during spatial differentiation. The coefficient bound therefore applies before taking the derivative sums or the class supremum. Value and tangent differences split into the same one-sided contractions. This includes $P=P_0/w_0$ for width $w_0$ and $\|P_0\|_{2\to2}\le1$ by Cauchy--Schwarz.

\begin{proposition}
If instead only $\|P\|_F\le1$ or $\|P\|_{2\to2}\le1$ is imposed, no finite simultaneous message suffices for $\eps<\tanh(\kappa/2)/2$ even at $d=t=2$ with one step and $g=\tanh$.
\end{proposition}
\begin{proof}
Take rows $(0,0)$ and $(s_0,1/2)$ with $0\le s_0\le1/4$. Initialize three disjoint blocks $U,V,W$ of $n$ copies each of $1,\kappa x_1,\kappa x_2$ respectively and one zero output. For $0\le\theta\le1/4$ use
\[
 P=\ind_U(\ind_V-2\theta\ind_W)^\T/(2n).
\]
Both norms equal $\sqrt{1+4\theta^2}/2$. The score of the second row is $n\kappa(s_0-\theta)/2$ for either query, and the first has score zero. Select one $W$ coordinate as value, copy its head into the output with unit step and zero local term, and read just that output. It equals
$\tanh((\kappa/2)/(1+\exp[-n\kappa(s_0-\theta)/2]))$.
For any finite list of distinct parameters choose a midpoint between each pair and take a common sufficiently large $n$. All pairs are separated by more than $2\eps$. The list size is arbitrary. This also applies under any bound $O(w_0^{-\gamma})$ on the two norms with a fixed positive prefactor and $\gamma<1$, by scaling $P$ accordingly.
\end{proof}

\section{Reducing interactions to scalar tests}\label{sec:tests}

Let $\cF$ consist of all scalar coordinates of the following functions of the integration variable $y$:
\begin{equation}\label{eq:tests}
  e^{S(x,y)},\qquad e^{S(x,y)}Dz(y),\qquad a^\T z_L(y),
\end{equation}
and their parameter derivatives. Take the union over all finite laws $\lambda$, all allowed models and directions, all layers where appropriate and all $x\in X$, using the fields of $\lambda$. In particular, the outer point $x$ is fixed while differentiating spatially in $y$. Write $d_{\cF}(\mu,\nu)=\sup_{f\in\cF}|(\mu-\nu)f|$ with $\mu f=\int f\,\ud\mu$.

\begin{lemma}[Replacement]\label{lem:replace}
For a $C^2$ gate and finite laws, $|J_\mu-J_\nu|$ and $|\dot J_\mu-\dot J_\nu|$ are at most $C d_{\cF}(\mu,\nu)$ uniformly in the queries, with $C$ independent of $d,t,L$ and width.
\end{lemma}
\begin{proof}
The initial state is bounded by two in sup norm. Inductively the state is bounded by two plus elapsed time. Indeed $\nm H_\infty\le\nm z_\infty\le3$ by positivity, the gate argument has absolute value at most seven, and the update adds at most $h_i$. Thus $|S|\le9$ and $Z\ge e^{-9}$. These bounds are simultaneous in the outer point. For $w=\dot z$ write $U=Bz+CH+b_i$. The differentiated step uses
\begin{align*}
 \dot S(x,y)&=w(x)^\T Pz(y)+z(x)^\T\dot Pz(y)+z(x)^\T Pw(y),\\
 \dot Z(x)&=\int e^S\dot S\,\ud\lambda,\qquad
 \dot V(x)=\int e^S\big(\dot S Dz(y)+\dot D z(y)+Dw(y)\big)\,\ud\lambda,\\
 \dot H&=(\dot V-H\dot Z)/Z,\qquad
 w_+=w+h_i g'(U)\big(\dot Bz+Bw+\dot C H+C\dot H+\dot b_i\big).
\end{align*}
Products with $g'$ are coordinatewise. The row and entry bounds imply $\nm{w_+}_\infty\le\nm w_\infty+C h_i(1+\nm w_\infty)$ and $\nm{w_0}_\infty\le2$. Hence $w$ is uniformly bounded by iteration. All the displayed operations on these ranges have Lipschitz constants independent of width using the same norms.

Let $e_i$ be the maximum over $X$ and coordinates of the two field errors for $z_i,w_i$. To compare integrals, first change only the measure under the $\mu$ fields, at cost at most $d_{\cF}$ per coordinate. Then change fields under $\nu$ at cost $Ce_i$. Division uses the lower bound for both actual denominators. Thus $e_0=0$ and
\[
 e_{i+1}\le (1+Ch_i)e_i+Ch_i d_{\cF}.
\]
Iterating and comparing the readout the same way proves the claim.
\end{proof}

\subsection{Derivative growth without a dimension factor}

For a scalar function $f$ define
\[
 D_j(f)=\left(\sum_{I\in[d]^j}\sup_{x\in X}|\partial_I f(x)|^s\right)^{1/s},
 \qquad D_0(f)=\sup_{X}|f|.
\]
Here $I$ is an ordered word of partial derivatives. Taking each supremum \emph{before} the sum will let different coordinates use different anchors.

\begin{lemma}\label{lem:gev}
If $g\in G^\sigma$, all $f\in\cF$ satisfy $D_j(f)\le M_* R_*^j (j!)^\sigma$ for constants independent of width, depth, law, $d$ and $\kappa\le1$. More precisely one may replace $R_*$ by $\kappa R_*$ upon replacing $M_*$ by $M_*/\kappa$.
\end{lemma}
\begin{proof}
For $\rho>0$ use $N(f)=\sum_{j\ge1}\rho^j D_j(f)/(j!)^\sigma$. One can truncate at any finite order throughout. The product rule gives
\[
 N(fh)\le D_0(f)N(h)+D_0(h)N(f)+N(f)N(h)
\]
because derivatives in disjoint sets of positions have product $\ell_s$ norm and $\binom ji^{1-\sigma}\le1$. For scalar composition one has
\begin{equation}\label{eq:chain}
 N(\phi(f))\le\sum_{k\ge1}\frac{\sup|\phi^{(k)}|}{(k!)^\sigma}N(f)^k .
\end{equation}
Indeed for a partition of $j$ derivative positions into $k$ blocks, order the blocks and divide by $k!$. For block sizes $n_1,\dots,n_k\ge1$ summing to $j$, the coefficient left after the normalization relative to the right side is
$(k!\prod_i n_i!/j!)^{\sigma-1}\le1$. The multinomial coefficient counts all length-$j$ strings with $k$ distinct symbols of multiplicities $n_1,\ldots,n_k$. Concatenating their constant blocks in arbitrary order gives $k!$ distinct strings. This proves \eqref{eq:chain} including mixed and repeated indices.

On their real ranges the scalar maps $g,g'$, exponential and reciprocal away from zero satisfy \eqref{eq:gev} with common enlarged constants. The shift from $g$ to $g'$ costs a factor $(j+1)^\sigma$, absorbed in the geometric constant. Thus the right side of \eqref{eq:chain} is at most $C N(f)$ for $N(f)$ sufficiently small. Linear combinations with bounded absolute coefficient sum and probability averages preserve the corresponding bounds by Minkowski.

Take $E_i$ to be the maximum $N$ over the coordinates of $z_i,w_i$ as fields on $X$. For the recursion in the outer point, integrated fields at the inner point are constants. Products, sums, integration and composition in \eqref{eq:head} and the displayed differentiated step form a fixed number of successive operations. Every intermediate absolute value is bounded by Lemma~\ref{lem:replace}'s estimates. Each operation therefore sends positive-order size $O(E_i)$ to $O(E_i)$ for sufficiently small $E_i$. In particular, terms with $\dot P$ or $\dot B$ have the same bound. This gives a fixed $c>0$ and $C$ such that
\[
 E_i\le c\quad\Longrightarrow\quad E_{i+1}\le (1+Ch_i)E_i .
\]
Since $E_0\le\rho$, take $\rho$ small enough that $\rho e^C\le c$. Applying the same argument to \eqref{eq:tests}, now with the outer state constant and the integration variable free, proves the first assertion with $R_*=\rho^{-1}$.

For the refinement, push the law forward by $x\mapsto\kappa x$, also rescale the fixed outer point, and use $A/\kappa$ in the radius-one network. For a derivative test leave $\dot A$ unchanged and multiply all other directions by $\kappa$. Values at scaled inputs are unchanged and tangents are multiplied by $\kappa$. The chain rule in the spatial variable supplies $\kappa^j$, and undoing the tangent scaling costs at most $1/\kappa$.
\end{proof}

For any prescribed $b_*>0$, if $\sigma<1+\alpha$ the excess factorial in the denominator absorbs every geometric factor, so
\begin{equation}\label{eq:small}
           D_j(f)\le M_b b_*^j (j!)^{1+\alpha}\qquad(f\in\cF).
\end{equation}
At equality \eqref{eq:small} holds for $\kappa R_*\le b_*$. The next section picks $b_*$ depending only on $r,s$.

\section{A multiscale representation for small derivative type}\label{sec:factor}

Assume \eqref{eq:small}, with $0<b_*\le1$ to be fixed. For dyadic integers $k=1,2,4,\ldots$ round each coordinate of $x$ toward zero to a multiple of
\[
 \eta_k=2^{-\lfloor(\log_2 k)/r\rfloor}.
\]
Call the result $a=a_k$, the remainder $y=x-a$, and the set of nonzero pairs $(i,a_i)$ the name $S$. A pair means a coordinate and its signed amplitude. Since $|a_i|/\eta_k$ is integral,
\begin{equation}\label{eq:grid}
 |S|\le\sum_i|a_i|/\eta_k\le\eta_k^{-r}\le k,\qquad
 \nm y_{s'}\le \nm y_\infty^{1-r/s'}\nm y_r^{r/s'}
 \le \eta_k^{r\alpha}\le 2 k^{-\alpha}.
\end{equation}
The evident endpoint convention applies when $s'=\infty$. Let $T_k f(x)$ be the degree-$k$ Taylor polynomial at $a_k$ evaluated at $x$. By the integral remainder, H\"older on ordered words and \eqref{eq:small},
\[
 |f(x)-T_k f(x)|\le M_b b_*^{k+1}((k+1)!)^\alpha \nm y_{s'}^{k+1}
 \le M_b(4b_*)^{k+1}.
\]
We use $T_1$ and the successive differences $T_k-T_{k/2}$. Convergence at each $x$ alone would not imply a small code for the average of these functions.

\begin{lemma}[Factoring the increments]\label{lem:factor}
For $b_*>0$ sufficiently small depending only on $r,s$, there exist finite arrays $U_{k,l}(x)$ and $W_{k,l}(f)$ for $0\le l\le k$ such that
\begin{equation}\label{eq:fact}
 f(x)=\sum_{k=1,2,4,\ldots}\sum_{l=0}^k
       \ang{U_{k,l}(x),W_{k,l}(f)},\qquad
 \nm{U_{k,l}(x)}_r\le1,\quad
 \nm{W_{k,l}(f)}_s\le C_b4^{-k}.
\end{equation}
Each index costs $O(k\log(2dk))$ bits. The data arrays can be dyadic for dyadic $x$.
\end{lemma}

\begin{proof}
We give the coefficient estimate first, with ordered words, and then pass to unordered monomials to bound both sides simultaneously.

\smallhead{Changing the anchor.}
Let $k\ge2$, $m=k/2$, $a'=a_m$ and $v=a-a'$. The coarse grid is nested, so $a'$ is determined by $a$. For any subset of named coordinates, rounding its restriction gives the corresponding restriction of $a'$. Moreover $\nm v_{s'}\le4k^{-\alpha}$ even under such restrictions. Expand the increment in $y$ using $x-a'=v+y$. For an ordered word $I$ of length $l$, the coefficient multiplying $y_I=\prod_{i\in I}y_i$ (counting multiplicities) is
\[
 F_I(a)=\frac{\partial_I f(a)}{l!}
 -\sum_{h=0}^{m-l}\sum_{J\in[d]^h}
       \frac{\partial_{I,J}f(a')v_J}{l!h!}.
\]
The second term is zero if $l>m$. Set $n=\max(0,m+1-l)$ and $u=l+n$. For $n>0$ the Taylor cancellation gives
\begin{equation}\label{eq:cancel}
 F_I(a)=\frac1{l!n!}\sum_{J\in[d]^n} v_J
       \int_0^1\partial_{I,J} f(a'+qv)\,n(1-q)^{n-1}\,\ud q .
\end{equation}
For $n=0$ use the empty word and point mass at $q=1$. Thus $k/2\le u\le k$ for $k\ge2$. For $k=1$ use $T_1$ alone and the point-mass formula with $n=0$ and $a'=a$.

\smallhead{Paying for the name.}
For every feasible named subset $E$ (one nonzero grid amplitude per selected index with $\ell_r$ norm at most one), write $a_E$ for its vector. Define
\[
 c_{E,I}=\sum_{F\subseteq E}(-1)^{|E|-|F|} F_I(a_F).
\]
Then $F_I(a)=\sum_{E\subseteq S} c_{E,I}$ by subset inversion. In \eqref{eq:cancel} at fixed $J$, only $F$ containing every coordinate of $J$ can contribute. Their factor $v_J$ is common. The remaining sum is a rectangular mixed difference along the $j$ distinct coordinates of $E$ outside $\operatorname{supp}J$, listed in increasing order as $Q$. At each $q$, each side of the rectangle has length at most $|a_i|$. Every intermediate point lies in $X$ by coordinatewise domination. Repeated integration of a derivative bounds the difference by
\[
 \prod_{i\in Q}|a_i|\ \sup_X|\partial_{I,J,Q}f|
 \ \le\ (j!)^{-1/r}\sup_X|\partial_{I,J,Q}f|.
\]
This follows from $\sum |a_i|^r\le1$ and $j^{-j}\le1/j!$, with empty product one.

Group the sum by $j$. For each $E,I$ apply H\"older over the allowed words $J$ using $\nm{(v_J)}_{s'}\le(4k^{-\alpha})^n$. In the resulting $\ell_s$ sum over $E,I,J$, $J,Q$ determine the index set of $E$ as $\operatorname{supp}J\cup Q$. There are at most $2^{|E|}\binom{k}{|E|}\le3^k$ choices of signed amplitudes on it by \eqref{eq:grid}. Summing over sorted distinct $Q$ costs at most $D_{u+j}(f)^s/j!$ after also summing over $I,J$, since all $j!$ orders of $Q$ give equal derivatives. In detail, with $A_W=\sup_X|\partial_W f|$,
\[
 j!\sum_{I,J,Q} A_{I,J,Q}^s
 =\sum_{I,J,Q}\sum_{\pi\in S_j} A_{I,J,\pi(Q)}^s
 \le \sum_{W\in[d]^{u+j}} A_W^s.
\]
The prescribed block lengths recover $I,J$ and the last block recovers the sorted distinct $Q$ and its permutation. Overlap with the first block causes no collision. Consequently,
\begin{align}
 \nm{(c_{E,I})_{E,I}}_s
 &\le\frac{3^{k/s}(4k^{-\alpha})^n}{l!n!}
           \sum_{j=0}^k\frac{D_{u+j}(f)}{(j!)^{1+\alpha}}\label{eq:cest}\\
 &\le M_b C_1^k b_*^{k/2} k^{\alpha l}\qquad (k\ge2).\nonumber
\end{align}
For the last line use $\binom{u+j}{j}^{1+\alpha}\le16^k$ and
$(u!)^{1+\alpha}/(l!n!)\le2^k k^{\alpha u}$, then $u-n=l$. At $k=1$ the first line gives a constant times $M_b$. This is where control of the order-$u$ cancellation and the $j$ additional named axes is needed together.

\smallhead{Sharing permutation multiplicities.}
Use one coordinate for $(E,I)$ with $I$ now sorted. If its orbit has size $m_I=l!/\prod_i m_i!$, where $m_i$ are letter counts, let $w_I$ be the smallest power of two at least $m_I^{1/s'}$. Pair
\[
     \ind_{\{E\subseteq S\}}w_I y_I
       \quad\text{with}\quad
     (m_I/w_I)c_{E,I}.
\]
The second array has $\ell_s$ norm at most \eqref{eq:cest} because $(m_I/w_I)^s\le m_I$. For the first put $p_I=|y_I|^r$. Over sorted words,
\[
 \sum_I m_I p_I=\nm y_r^{rl}\le1,\qquad
 \sum_I p_I\le e^k(2\eta_k^r)^l\le e^k(2^{r+1}/k)^l.
\]
For the latter, bound the degree-$l$ coefficient of $\prod_i(1-z|y_i|^r)^{-1}$ at $z=(2\eta_k^r)^{-1}$ using $-\log(1-u)\le2u$ for $0\le u\le1/2$. By H\"older, with $\theta=r/s'<1$,
\[
 \sum_I w_I^r p_I
 \le 2^r\Big(\sum_I m_I p_I\Big)^\theta
         \Big(\sum_I p_I\Big)^{1-\theta}.
\]
The $\theta=0$ case is direct. There are at most $2^k$ copies for the names of one row. Taking the $r$th root gives $C_2^k k^{-\alpha l}$ as a bound on the first array's norm.

Divide the data array by a dyadic power of two between this bound and twice the bound. Multiply its partner by the same number. Choose $b_*<1/4$ with $C_1 C_2\sqrt{b_*}\le1/4$. The first-level constant can be absorbed into $C_b$. Summing the exact increments and using Taylor convergence proves \eqref{eq:fact}. The name has at most $k$ indices and signed integers of magnitude at most $k$, and the sorted word length is at most $k$. This proves the coding assertion.
\end{proof}

\subsection{From the representation to a message}

\begin{lemma}[Signed counters]\label{lem:counter}
Given rows of $\ell_r$ norm at most one, their mean can be approximated in $\ell_{s'}$ to error $(2h)^{r\alpha}$ using $\lceil h^{-r}\rceil$ signed counters for any dyadic $0<h\le1$. The guarantee holds through arbitrary binary merges. Each stored value uses $O(\log(2t/h))$ bits in addition to its coordinate name.
\end{lemma}
\begin{proof}
For $h=1$ return zero. Otherwise round input magnitudes down to multiples of $h$ preserving signs. Each row then has absolute sum at most $h^{1-r}$ and at most $J=\lceil h^{-r}\rceil$ occupied coordinates. At a merge add dictionaries and subtract the $(J+1)$st largest magnitude from all magnitudes, flooring at zero. Use decrement zero when no reduction is necessary.

At every node of count $t$ with retained vector $c$, the coordinate error against the sum of rounded rows is bounded by $(th^{1-r}-\nm c_1)/(J+1)$. The numerator is nonnegative at leaves, superadditive at joins before decrement and increases by at least $J+1$ times the decrement. Rounding adds at most $th$ per coordinate, so the total sup error is at most $2th$. Every retained coordinate lies between the sum of original negative entries and the sum of original positive entries there. The absolute error is bounded by the sum of absolute entries coordinatewise. Its $\ell_r$ norm is at most $t$ by Minkowski. Interpolate as in \eqref{eq:grid}, divide by $t$, and use the lattice and magnitude bound $t$ for the bit count.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:up}, part 1]
Let $\tau$ be a sufficiently small constant multiple of $\eps$. Round inputs toward zero to a common dyadic grid of step $\zeta$ with $D_1(f)\zeta^{r\alpha}\le\tau/3$ for every test, possible by \eqref{eq:small}. This changes each test mean by at most $\tau/3$ by the mean value bound and \eqref{eq:grid}'s interpolation. For each $k$ use the largest power of two $h_k\le1$ satisfying
\[
 C_b4^{-k}(2h_k)^{r\alpha}\le \tau 2^{-k-2}/(k+1).
\]
Apply Lemma~\ref{lem:counter} separately to each data array on the rounded inputs, omitting levels with $h_k=1$. Since $\ell_r$ bounds $\ell_{s'}$, \eqref{eq:fact} gives uniform test error at most $\tau/4$ on the rounded law. For active levels the next larger power fails, so
\[
 J_k=\lceil h_k^{-r}\rceil
 \le C\tau^{-1/\alpha}(k+1)^{1/\alpha}2^{-k/\alpha},
 \qquad \log(1/h_k)=O(\log(2/\tau)).
\]
There are $k+1$ arrays per level. Summing index lengths, occupancy and counter values, including the exact count, costs $O(\tau^{-1/\alpha}\log(2dt/\tau))$ bits by geometric summability. Constants and grid rules are public.

Enumerate all histories of the given length on the finite input grid in $X$ and all binary merge trees. Choose the first reproducing the dictionaries. The rounded history is one candidate. Any match has test distance to the original law at most $\tau/3+2(\tau/4)\le\tau$, as the same arrays estimate both means. Lemma~\ref{lem:replace} finishes the proof. This is a finite search with public grid and membership comparisons. The merge itself never invokes this decoder.
\end{proof}

\subsection{What can be computed from counters}
For local networks with $C=0$ and $\dot C=0$ at every step, the readout and tangent are known functions of the row. Pair their coefficient arrays directly with the counter means, taking zero on omitted levels. The preceding error proof applies without reconstructing a law. For $J$ stored entries the arithmetic cost is $O(J)$ in addition to at most $J$ coefficient evaluations per test. For a name $E$ sum over its $2^{|E|}$ restrictions. The order-$h$ sum for the anchor change is a single repeated directional derivative along $v$. There are at most $k+2$ derivative evaluations per restriction, each of total order at most $k$. Mixed derivatives of a computational graph use one formal variable per differentiation, setting its square to zero, so multiplication costs at most $3^k$ scalar operations by subset convolution. Scalar composition by a truncated Taylor series adds polynomial factors in $k$ with exact gate derivatives through order $k+1$ supplied. Active $k=O(\log(2/\eps))$, giving polynomial arithmetic cost for fixed constants. This need not be well conditioned. A perturbation turning attention on via $\dot C$ is outside the shortcut.

For the interacting case, here is an oracle reduction for $\alpha>1/2$. Let $q=s'$ if finite, otherwise $q=\max(2,\log(2D))$ with $D$ the largest ambient array length. Then $q\ge2$, $q\ge r$ and $\|v\|_{s'}\le\|v\|_q\le e\|v\|_{s'}$. Use the same active-level rule with $2^{-k-2}$ replaced by $(3/8)^k/8$ on its right side, so the error allowance per array is proportional to $\tau(3/2)^k/(k+1)$. The geometric bit sum is unchanged in order. Let $c_{k,l}$ denote each retained counter mean. Minimize
\[
 F(z)=\sum_{\rm active}4^{-k}\|z_{k,l}-c_{k,l}\|_q^2
\]
over the convex hull of concatenated data arrays on the rounded grid. The true rounded mean makes $F=O(\tau^2)$ since $\sum_k(9/16)^k<\infty$. Any point with that accuracy has $O(\tau)$ test error by Cauchy--Schwarz in the weighted sum, including the counter errors and omitted-level bound. A smaller constant in $\tau$ thus suffices.

A conditional gradient step \cite{jaggi} minimizes the linearization over a single rounded row, then moves a fraction $2/(j+2)$ toward that atom at iteration $j\ge0$. Along a line $x+th$, the second derivative of $\|x+th\|_q^2$ is bounded above by $2(q-1)\|h\|_q^2$ by dropping the nonpositive term and using H\"older, with the zero crossing handled directly. Each block has diameter at most two in this norm. Thus for the excess objective $e_j$ above the minimum and step $\lambda_j$,
\[
 e_{j+1}\le (1-\lambda_j)e_j+Cq\lambda_j^2,
\]
by convexity and $\sum_k(k+1)4^{-k}<\infty$. Induction gives $e_j=O(q/(j+1))$. Hence $O(q/\tau^2)$ exact linear minimizations suffice and the support has this order as well. The bound counts oracle calls. The coordinate arrays can be enormous and the search for the best row can be difficult. This construction gives a positive rule, without requiring that its frequencies be multiples of $1/t$.

\section{A different code for limited regularity}\label{sec:sample}

A sample of $O(\eps^{-2})$ rows is not by itself a bit bound of that order. A row can have $d$ nonzero entries. We use many inexpensive low-precision samples and progressively fewer high-precision corrections. To justify this allocation we need the complexity of a \emph{difference} of tests to shrink with the quantization error.

Set $a_*=\min(1/2,1/s)$ and
\[
 q_l(x)=\text{rounding toward zero at step }2^{-\lceil l/(r\alpha)\rceil},
 \qquad l\ge0 .
\]
Then $\nm{x-q_l(x)}_{s'}\le2^{-l}$ and a rounded row costs at most $C2^{l/\alpha}(\log(2d)+l)$ bits by the same counting as \eqref{eq:grid}. Define $\Delta_0 f=f(q_0)$ and $\Delta_l f=f(q_l)-f(q_{l-1})$ for $l\ge1$, with the arguments understood as maps on $X$.

\begin{lemma}[Increment complexity]\label{lem:rad}
For any $m$ rows $x_i\in X$ and independent uniform signs $\epsilon_i$, a $C^{2,1}$ gate satisfies
\begin{equation}\label{eq:rad}
 \E\sup_{f\in\cF}\left|\frac1m\sum_{i=1}^m \epsilon_i\Delta_l f(x_i)\right|
 \le C\,2^{-l}\sqrt{l+1}\,m^{-a_*}.
\end{equation}
The constant is uniform over $m,d,l$.
\end{lemma}
\begin{proof}
Write $\mathcal R$ for the left-side functional of a class of vectors in $\R^m$. For $l\ge1$ put
\[
 v_i=2^{l-1}(q_l(x_i)-q_{l-1}(x_i)),\qquad
 u_i(q)=q_{l-1}(x_i)+q(q_l(x_i)-q_{l-1}(x_i)).
\]
The vectors $v_i$ have $\ell_{s'}$ norm at most two. For $q\in[0,1]$, $u_i(q)\in X$. The fundamental theorem of calculus represents the increment as $2^{1-l}\int_0^1\partial_{v_i} f(u_i(q))\,\ud q$. It suffices to bound the directional class at fixed $q$ by $C\sqrt{l+1}m^{-a_*}$, since the supremum can be moved inside the integral. For level zero take $u_i=q_0(x_i)$ and drop spatial differentiation.

\smallhead{Input classes.}
For $b_i=u_i$ or $v_i$, the absolute complexity of all unit $\ell_s$ rows acting on $b_i$ is $\E\nm{\sum_i\epsilon_i b_i}_{s'}/m$. For $1<s'\le2$, Jensen and the second moment give
$\E\nm{\sum_i\epsilon_i b_i}_{s'}^{s'}\le\sum_i\nm{b_i}_{s'}^{s'}$.
For finite $s'\ge2$, the scalar Khintchine bound and Minkowski in $\ell_{s'/2}$ give
\[
 \E\nm{\textstyle\sum_i\epsilon_i b_i}_{s'}
   \le C\sqrt{s'}\left(\textstyle\sum_i\nm{b_i}_{s'}^2\right)^{1/2}.
\]
If $s'=\infty$, each $b_i$ has support at most $C2^{l/\alpha}$ and bounded sup norm. Use the preceding display with $p=\max(2,1+l/\alpha)$ in place of $s'$, bounding the sup norm by the $\ell_p$ norm. The $\ell_p$ norms of $b_i$ are uniformly bounded. These estimates give the required bound at initialization, including the class of bounded constants with complexity $O(m^{-1/2})$.

\smallhead{Closure under one step.}
Consider coordinate classes evaluated simultaneously at the sample points for $z,w=\dot z$, their spatial derivatives in the given directions, and the mixed derivative $\partial_v w$. When differentiating in space hold the law fixed. All coordinates are uniformly bounded. Indeed the real value and tangent bounds are in Lemma~\ref{lem:replace}. For spatial differentiation of a step at the outer point, inner fields are constants. The sup norm of the spatial derivative grows by a factor at most $1+Ch_i$ because all scalar derivatives in the step are bounded. In the mixed derivative the additional terms are products of already bounded first derivatives with bounded coefficients, giving a recurrence $E_+\le(1+Ch_i)E+Ch_i$. Initial spatial derivatives are bounded by two, using the input row constraints.

Here are the complexity estimates for these operations. Absolute convex hull leaves $\mathcal R$ unchanged, sums cost at most the sum, and bounded constant vectors cost $O(m^{-1/2})$. For a fixed Lipschitz scalar map on the relevant interval, scalar contraction applied after subtracting its value at a fixed point bounds the new complexity by $C(\mathcal R+m^{-1/2})$. One may extend the map constantly beyond the endpoints before centering at zero. The absolute version follows from the one-sided contraction inequality by adjoining zero and bounding the two signs of the supremum separately. Products of bounded coordinates obey the same bound in terms of the sum of the two complexities by polarization and contraction for the square. Probability averages of vectors indexed by inner points lie in the convex hull. For instance with the outer point varying, $Pz(y)$ at a fixed inner point is a constant coefficient vector of bounded $\ell_1$ norm. The same observation applies to $\dot P z(y)$ and $P w(y)$. Hence the score, integrands, division, and their differentiated forms all obey these bounds by a fixed number of applications. The highest derivative enters through
\[
 \partial_v\{g'(U)\dot U\}
 =g''(U)(\partial_v U)\dot U+g'(U)\partial_v\dot U .
\]
Consequently contraction needs only the Lipschitz constants of $g,g',g''$ on the interval. The first two follow from bounded first and second derivatives, and the third is precisely the additional $C^{2,1}$ assumption. No derivative of $g''$ is taken. This relaxation concerns the static sampling construction alone. No sample-dependent choice of a new law for each $i$ is allowed.

\smallhead{Depth.}
For a finite step cap $N$, let $R_N(t')$ be the maximum of the four absolute complexities over the corresponding unions of all coordinates, models with at most $N$ steps and elapsed time at most $t'\le1$, and all laws. Include the initialization. The one-step estimates bound the complexity of the update \emph{per unit time} at starts up to $u$ by $C(R_N(u)+m^{-1/2})$. For each model express the state as initialization plus the time integral of the piecewise constant updates, padded by zero after its last step. For a fixed sign vector, bound the absolute integral by integrating the pointwise supremum. Then
\[
 R_N(t')\le C\sqrt{l+1}\,m^{-a_*}
       +C\int_0^{t'}(R_N(u)+m^{-1/2})\,\ud u .
\]
The bound uses a nondecreasing envelope, so no regularity in the chosen step partition is needed. Gronwall and the increasing union over $N$ give $O(\sqrt{l+1}\,m^{-a_*})$. Finally, for \eqref{eq:tests} as functions of the inner variable, the outer fields are constants with the same uniform bounds. The same fixed operations apply, proving \eqref{eq:rad}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:up}, part 2]
The uniform spatial Lipschitz bound in $\ell_{s'}$ follows by the spatial argument in Lemma~\ref{lem:rad} with arbitrary unit directions. Choose $L_0=\lceil\log_2(C/\tau)\rceil$ so the law rounded at level $L_0$ incurs test error at most $\tau/4$. The grids are nested. For each level through $L_0$ sample with replacement
\[
 m_l=\left\lceil C'\tau^{-1/a_*}(l+1)^{3/a_*}2^{-l/a_*}\right\rceil
\]
rows from the fine-grid law, retaining just their level-$l$ roundings. Estimate the mean of $\Delta_l f$ by the corresponding average, reconstructing the coarser rounding as needed. Ordinary symmetrization with a ghost sample and \eqref{eq:rad} bound the expectation of the supremum of the total estimation error against the fine law by
\[
 2C\sum_{l=0}^{L_0}2^{-l}\sqrt{l+1}\,m_l^{-a_*}\le\tau/4
\]
for sufficiently large $C'$. Thus a good string exists for each law. There are only finitely many fine-grid empirical laws at fixed $t$. Assign each one such a string, and decode any used string to a fixed law assigned it. The original and decoded laws have test distance at most $3\tau/4$. This deterministic existence proof may require a nonconstructive choice of codebook. Take $\tau$ a sufficiently small multiple of $\eps$ and apply Lemma~\ref{lem:replace}.

The bit count is bounded by
\[
 C\sum_{l=0}^{L_0}2^{l/\alpha}(\log(2d)+l)
 \left[1+\tau^{-1/a_*}(l+1)^{3/a_*}2^{-l/a_*}\right].
\]
If $\alpha>1/2$, then $\alpha\le1/s$ implies $a_*=1/2$ and $1/\alpha-1/a_*<0$. The weighted sum converges after removing the logarithmic factor and the ceiling cost is of smaller order. If $\alpha\le1/2$, then $\alpha\le a_*$ and bounding by the last exponential times a polynomial in $L_0$ gives the stated second bound.
\end{proof}

\subsection{A strict improvement on the critical line}\label{sec:hybrid}
At equality the geometric constant in \eqref{eq:small} may be too large for the infinite deterministic construction. We can still improve on exponent two by spending extra bits on one anchor and sampling only changes in the error of the polynomial there.

\begin{theorem}[Finite critical type]\label{thm:hybrid}
For $\alpha>1/2$ and $g\in G^{1+\alpha}$, at any fixed allowed scale, some $\delta_g>0$ depending also on $r,s,\kappa$ satisfies
\[
 B_g\le C\eps^{-2+\delta_g}\log^{C}(2dt/\eps).
\]
This is a static bound with a possibly nonconstructive codebook. The improvement is pointwise in the gate.
\end{theorem}

\begin{lemma}[Complexity of high directional derivatives]\label{lem:jet}
Suppose $\alpha>1/2$ and $g\in G^\sigma$. Fix sample points $u_i\in X$, $1\le i\le m$, and for each point fix any $n$ directions of $\ell_{s'}$ norm at most one. Write $\partial^{[n]}_i$ for the mixed derivative along that list at $u_i$. Then
\[
 \E\sup_{f\in\cF}\left|m^{-1}\sum_i\epsilon_i\partial_i^{[n]}f\right|
 \le C^{n+1}(n!)^\sigma\sqrt{\log(2d)/m}.
\]
\end{lemma}
\begin{proof}
Use $\|{\cal A}\|_{\rm c}=\sup_{a\in{\cal A}}\|a\|_\infty+
\sqrt{m/\log(2d)}\,{\cal R}({\cal A})$ for a class of sample vectors. This functional is subadditive under sums, unchanged by absolute convex hull and satisfies
$\|{\cal A}{\cal B}\|_{\rm c}\le C\|{\cal A}\|_{\rm c}\|{\cal B}\|_{\rm c}$
for coordinatewise products. Rescale each nonzero class to unit functional and use polarization and contraction on $[-2,2]$. Allowing independent choices in the factors only enlarges the class. Linear rows on fixed unit directions or on inputs have bounded functional by Lemma~\ref{lem:rad}, using $p=\max(2,\log(2d))$ for $s'=\infty$. Here $a_*=1/2$. Its zero-order recursion gives a bounded functional on all intermediate real fields, including parameter tangents. Inner fields held fixed across the sample contribute bounded constants.

For a scalar operation $\phi$ in the recursion and zero-order argument class ${\cal U}$, contraction gives
\[
 \|\phi^{(b)}({\cal U})\|_{\rm c}
 \le C\big(\sup|\phi^{(b)}|+\sup|\phi^{(b+1)}|\big)
 \le C_0 C_1^b (b!)^\sigma .
\]
This includes $g'$ and the reciprocal on the real denominator interval. Take the largest functional of the derivative classes at order $j$ over fixed direction lists, with the supremum over models, coordinates and laws \emph{inside} each class. Denote it by $A_j$. For finite truncation $J$ consider $H=\sum_{j=1}^J A_j\rho^j/(j!)^\sigma$. Each block of a partition inherits a fixed sublist of directions, possibly varying by observation. The ordered-block calculation of \eqref{eq:chain} and at most $b$ product constants show that composition has positive-order sum at most
$C_0\sum_{b=1}^J (C_2 H)^b$.
For products the Leibniz bound preceding \eqref{eq:chain} holds with a constant multiplier. Integrals over the fixed inner variable use convex hulls. Thus a per-unit-time update has sum at most $CH$ while $H\le c$, independently of $J$ and the step cap.

At each order take the envelope of state and tangent classes up to time $u$ under a finite step cap. Initialization has only order one with bounded functional. Integrate the piecewise constant updates as in Lemma~\ref{lem:rad}. The updates for a cap of $N$ use starts with at most $N-1$ completed steps. If the latter envelope is at most $C_3\rho e^{Cu}$, then
\[
 H_N(t')\le C_3\rho+C\int_0^{t'}H_{N-1}(u)\,\ud u\le C_3\rho e^{Ct'} .
\]
Take $C_3\rho e^C<c$ and induct from zero steps. Passing to the union, then applying the test operations with the inner variable free, proves the claim by reading off each coefficient.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:hybrid}]
Use the nested grids $q_l$ above and the same fine-grid law. Choose integer $k\ge1$ and let $l_0=\lceil\alpha\log_2(Mk)\rceil$ with $M\ge1$ a fixed large constant. Below $k$ is proportional to $\log(1/\tau)$, hence $l_0<L_0$ for small $\tau$. Write $a=q_{l_0}(x)$ and $P_k f(x)$ for the Taylor polynomial of degree $k$ at $a$, evaluated at $x$. Its mean is the deterministic part.

\smallhead{Cost of one polynomial.}
For order $l\le k$ use the subset expansion of $\partial_I f(a)/l!$ directly. There are at most $H_0=\lceil C_{r,s} M k\rceil$ named coordinates in a row and the sum of their absolute integer amplitudes is at most $H_0$. The mixed-difference bound \eqref{eq:cest} with $n=0$, no anchor subtraction and $j\le H_0$ gives the coefficient norm
\[
 \frac{3^{H_0/s}}{l!}\sum_{j=0}^{H_0}\frac{D_{l+j}(f)}{(j!)^{1+\alpha}}
 \le \exp(C_M k)\, k^{\alpha l}.
\]
Indeed use Lemma~\ref{lem:gev}, $\binom{l+j}{j}\le 2^{l+j}$ and $l!\le k^l$. The sorted-word data factor has norm at most $\exp(C_M k) k^{-\alpha l}$ by the multiplicity argument in Lemma~\ref{lem:factor}, since the remainder from $a$ has maximum coordinate at most $k^{-1/r}$ and the number of subset copies is at most $2^{H_0}$. Rescale dyadically so the row norm is at most one. The partner norm is at most $\exp(C_M' k)$. With error $\tau/[8(k+1)]$ per paired mean, Lemma~\ref{lem:counter} therefore costs at most
$\exp(A k)\tau^{-1/\alpha}\log^C(2dt/\tau)$ bits, absorbing polynomial factors in $k$ into the exponential.

\smallhead{Sampling the remainder.}
Put $R=f-P_k f$. It vanishes at $q_{l_0}$. For $l>l_0$ the segment between successive roundings has the same anchor by nesting and coordinatewise rounding. At any point $u$ of that segment put $w=u-a$, so $\|w\|_{s'}\le 2^{-l_0}$. Differentiating the polynomial with this fixed anchor, for $\|v\|_{s'}\le1$,
\[
 \partial_v R(u)=\frac{1}{k!}\int_0^1 k(1-q)^{k-1}
 \partial_v\partial_w^k f(a+qw)\,\ud q .
\]
Use the common scale factors $2^{l-1}$ on every segment step and $2^{l_0}$ on every displacement from its anchor. These give directions of norm at most one since rounding is toward zero. The lists vary by row but are fixed before taking signs. Every sample vector uses one shared law, test and parameter direction. Apply Lemma~\ref{lem:jet} inside this integral and the segment integral. Since the segment length is at most $2^{1-l}$, the increment complexity is at most
\[
 2^{1-l}\frac{C^{k+2}((k+1)!)^{1+\alpha}}{k!}
 (Mk)^{-\alpha k}\sqrt{\log(2d)/m}
 \le C' 2^{-l-k}\sqrt{\log(2d)/m}
\]
on choosing $M$ sufficiently large once. A pointwise bound on a Taylor tail alone would not suffice.

Take $\lceil C''\tau^{-2}4^{-l-k}(l+1)^4\log(2d)\rceil$ samples at each finer level. Symmetrization as before bounds the expected uniform estimation error by $\tau/8$ for large $C''$. These samples cost at most
$C(\tau^{-1/\alpha}+\tau^{-2}4^{-k})\log^C(2dt/\tau)$
bits since $1/\alpha<2$. A good string exists for each fine law. Decode a representative with the same counters and a good common sample string, using the public codebook argument above. The two errors of $\tau/8$ for each law and the original rounding cost at most $\tau$ in total. Lemma~\ref{lem:replace} applies.

Finally take $k=\lfloor c\log(1/\tau)\rfloor$, $c=(2-1/\alpha)/(A+\log 4)>0$. Balancing the two costs gives $\delta_g=c\log 4$. The constant $A$ can depend badly on the derivative type. Together with Theorem~\ref{thm:low}, under the size and growth conditions of Corollary~\ref{cor:exp}, the result gives critical examples with lower and upper limiting exponents both strictly between $1/\alpha$ and two. It does not identify either limit exactly or prove their equality.
\end{proof}

\section{Cancellation and operational precision}\label{sec:checks}

We tested the harmonic and the change of anchors separately. The protocol, code and full tables accompany the source. The checks target cancellation, indexing and numerical scale. They do not estimate an asymptotic storage exponent from small instances.

\smallhead{A gate with a small perturbation.}
Take $r=s=\kappa=\omega=1$, $\sigma=3$, $\xi=10^{-8}$ in \eqref{eq:gate}. For $a=0,1,2$, the absolute derivative sums before multiplying by $\xi$ are bounded by
\[
 \pi^a\left[\sum_{j=1}^{256}j^{2a}e^{-j^{2/3}}
     +\tfrac32\Gamma(3a+3/2,256^{2/3})\right],
\]
by the decreasing integral bound on the tail, where $\Gamma$ denotes the upper incomplete gamma function. Numerical upper estimates rounded up are $0.965$, $54.8$, and $27703$. These leave a wide margin for monotonicity and convexity. Independently one can bound the entire sum by the integral from zero plus the maximum summand, by unimodality, obtaining bounds below $2.4,60,30000$, respectively.

For even $p=4,\ldots,18$ use complementary halves of the cube with membership sign given by the parity of the first $h=\max(3,\lfloor p/4\rfloor+1)$ bits times a seeded random sign on the remaining bits. These tests use $N/2$ rows per law, without padding. An integer Walsh transform checks all vanished characters through degree $h-1$. A second integer calculation uses the four phases of $(-i)^{\mathrm{distance}}$ to check the squared norm identity for the full response and selects a maximizing row. The harmonic is $n=(p/2)^2$. We compute the resulting response on 8192 equally spaced biases, using $j\le256$, and independently evaluate the largest grid gap from its signed Hamming histogram at 60 decimal digits. The uniform error of truncating the gap is below $7\cdot 10^{-25}$ by the integral tail. The finite frequency indices have no cross-mode alias into the tested mode.

\begin{table}[ht]
\centering\small
\caption{One pair per dimension. Each row compares the coefficient in \eqref{eq:fourier} with a maximum over real biases at the selected input projection.}
\label{tab:finite}
\begin{tabular}{rrrrrr}
\toprule
$p$&Rows per law&Matched degree&Coefficient magnitude&Grid gap&Ratio\\
\midrule
4&8&2&$5.11\cdot10^{-10}$&$4.83\cdot10^{-9}$&9.45\\
6&32&2&$1.56\cdot10^{-10}$&$8.82\cdot10^{-10}$&5.65\\
8&128&2&$9.58\cdot10^{-11}$&$7.45\cdot10^{-10}$&7.78\\
10&512&2&$3.67\cdot10^{-11}$&$1.77\cdot10^{-10}$&4.82\\
12&2,048&3&$1.16\cdot10^{-11}$&$1.23\cdot10^{-10}$&10.57\\
14&8,192&3&$5.36\cdot10^{-12}$&$4.62\cdot10^{-11}$&8.62\\
16&32,768&4&$2.21\cdot10^{-12}$&$2.38\cdot10^{-11}$&10.77\\
18&131,072&4&$7.81\cdot10^{-13}$&$6.25\cdot10^{-12}$&8.00\\
\bottomrule
\end{tabular}
\end{table}

The absolute discrepancy between the direct high-precision value and its floating grid evaluation was below $8\cdot10^{-25}$ in all cases. At $p=18$, the two data sets agree on 4,048 Walsh characters. The largest observed gap there is well below ordinary single-precision relative resolution at unit scale. The mathematical result permits arbitrarily small $\eps$. It does not imply an operational reason to retain extra bits at common training tolerances.

\smallhead{Growing slope.}
For unit $\ell_1$ rows and $\kappa=1$, take the two opposite parity halves of an even-dimensional cube. With equal projection coefficients $1/p$, slope $p$ and bias $1/p^2$, the absolute value gap falls from $0.01522$ at $p=4$ to $9.73\cdot10^{-13}$ at $p=20$. The derivative transform at $\nu=\pi p^2/4$ agreed with separate quadrature to absolute error below $10^{-37}$ for $p=4,8,12$ in 60-digit arithmetic. These pairs check the extraction, without claiming a finite packing from one pair. The supplement also checks 30 explicit rank-one scores, 15 packing margins, 770 residual monomials and 2,496 segment cases.

\smallhead{Nested centers and counters.}
For $f(x)=\exp(w^\T x)$ with $\nm w_s=1$, we compared direct Taylor increments with the pairing in Lemma~\ref{lem:factor} on 18 signed rows of dimension four per configuration, $k\in\{1,2,4,8\}$ and $r=s\in\{1,4/3\}$. Maximum absolute deviation was below $5\cdot10^{-16}$. The $r=s=1$, $k=8$ case exercised 82,170 nonzero row entries including copies indexed by subsets. For this finite diagnostic we normalized the concatenated row array by its largest observed norm, then used $h=1/16$ and a balanced merge. All eight errors obeyed Lemma~\ref{lem:counter}, with five pruning events in four configurations. The theorem uses public per-level bounds and may need far more work than this small check.

\section{Related work and limits of the result}

\smallhead{Data summaries.}
Polynomial summaries for nonlinear inference \cite{pass}, discrepancy-based learning coresets \cite{kl}, model-independent subset selection \cite{tukan} and attention coresets \cite{liberty} address overlap between queries before a final model is chosen. The analytic companion \cite{post} already includes the bounded residual model, a deterministic signed merge, the high-dimensional linear lower bound, sparse Taylor centers and sharing a monomial's multiplicity. These are starting points here. Our proof for superfactorial derivatives needs a shrinking Taylor radius. The change of center and cancellation in \eqref{eq:cancel} let the precision of the names grow with the order, while \eqref{eq:cest} charges for all possible names. We present the proofs so no private result is needed.

\smallhead{Geometry and the lower bound.}
Li, Wang and Woodruff \cite{lww} use a Boolean cube matrix and its Fourier structure in subspace sketch lower bounds. The low-dimensional setting is further studied in \cite{llw}. Our comparison concerns additive empirical error under two norm constraints. We use bias integration to isolate an orthogonal tensor power for \emph{one fixed smooth function} across scales, inside a large common moment fiber. Neither the tensor power identity nor the idea of testing a Hamming-symmetric matrix is new. Entropy and approximation of convex hulls of smooth ridge dictionaries \cite{sx} are especially close to the local subfamily here. The simultaneous high-dimensional bit count and the nonlinear dependence of queries on the input law are important to our formulation.

\smallhead{Analysis.}
Fourier analysis of ridge responses is classical \cite{sonoda}. Norm control in attention also underlies Lipschitz normalization \cite{norm}. Here we use the former to count distinguishable inputs and the latter question takes the form of a width-uniform storage requirement. The high-order chain rule belongs to the theory of Gevrey mappings \cite{hss}. Dimension-independent sparse approximation with weighted derivatives has a substantial literature, including parametric equations \cite{bcd}. Variation and norm bounds on generalization for networks \cite{bk,marion,tt} motivate the time and row constraints. Multilevel sampling \cite{giles} supplies the idea of allocating fewer samples to smaller corrections. Here one has to price the bits of a quantized row and control a spatial derivative of an entire class of parameter derivatives. The exponent reflects the cost of retaining input information rather than the sample count alone.

\smallhead{Open problems.}
Can the critical exponent be read from a numerical derivative type or from localized spectral tails? The hybrid bound rules out exponent two for a fixed critical gate under Corollary~\ref{cor:exp}. The spectral test provides a sufficient obstruction with controlled tails. It gives no necessary and sufficient test for an individual gate. A second question is whether one can decode interacting models without a global oracle in time polynomial in the message length, dimension and requested network size while controlling floating-point error. Finally the entry-sum score budget, time bound and absence of positional addresses limit what the network can amplify. Departures from these assumptions require new analysis. There is no implication here for the memory of an unrestricted language model or for the generalization of a trained learner.

\end{document}